\documentclass[11pt,letterpaper]{article}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Tr}{\operatorname{Tr}}
\title{A heterotic orbifold counterexample to the positive-cone conjecture}
\author{Christopher D. Long}
\date{20 December 2026}
\hypersetup{allcolors=blue!50!black}
\hypersetup{pdfauthor={Christopher D. Long},pdftitle={A heterotic orbifold counterexample to the positive-cone conjecture}}
\begin{document}
\maketitle
\begin{abstract}
We exhibit a modular-invariant four-dimensional tree-level supersymmetric
$E_8\times E_8$ heterotic $T^6/\Z_3$ orbifold with two discrete Wilson lines.
Its massless chiral matter has nonnegative charge under the unique anomalous
Abelian direction, yet a non-Abelian-invariant holomorphic polynomial has
strictly positive charge lying entirely in that direction. In fact the
projected charge monoid is exactly $4\Z_{\geq 0}$. We determine the entire monoid as $\Z^9\oplus\Z_{\geq0}$ and its pure anomalous charges as $8\Z_{\geq0}$. This disproves
the positive-cone conjecture of Aldazabal and Ib\'a\~nez in its perturbative
massless-spectrum formulation. The perturbatively generated Fayet--Iliopoulos
term cannot be canceled by massless scalar expectation values in the
leading D-term. We prove a general anomaly-free projection criterion, applying in particular to self-dual matter with two copies of each species, and distinguish this holomorphic obstruction from physical weak-gravity bounds. The spectrum, anomaly identity and charge lattice are certified by finite integer enumeration. This is not a construction
of a loop-corrected supersymmetric Minkowski vacuum.
\end{abstract}

\section{Statement and construction}
Aldazabal and Ib\'a\~nez \cite[Sec.~2]{AI} conjecture that the monoid
$M$ of Abelian charge vectors of holomorphic non-Abelian-singlet
polynomials in the massless chiral multiplets of a perturbative
$\mathcal N=1$ heterotic compactification is a sublattice of the full
charge lattice. In particular, $b\in M$ would imply $-b\in M$.
Their explicit motivation is the existence of a nearby FI-canceling
D-flat direction in such compactifications, including anomalous
$U(1)$ factors. The perturbative FI mechanism goes back to \cite{DSW}. We work at the orbifold point and use the chiral
spectrum prior to the one-loop FI displacement, as in that statement.

\begin{theorem}
There is a modular-invariant symmetric $E_8\times E_8$ heterotic
$T^6/\Z_3$ embedding with gauge algebra
$\mathfrak{su}(2)^6\oplus\mathfrak u(1)^{10}$ and a Cartan direction
$Y$ along its nonzero mixed gravitational anomaly, such that
\[
  Y/2\in M,\qquad -Y/2\notin M.
\]
Here charge vectors are represented in the Abelian subspace of the
Euclidean gauge Cartan. Every massless chiral field has
$Y$-charge $0$ or $2$. In particular, $M$ is not a group.
\end{theorem}

Take a factorizable $A_2^3$ torus with the twist
$v=(1,1,-2)/3$, at generic invariant geometric moduli away from
extra momentum/winding gauge enhancements.
In the conventional Euclidean realization of the gauge lattice
$L=E_8\oplus E_8$ (roots have squared norm $2$), put
\begin{align*}
S_0&=(2,2,-2,2,2,0,2,2;\ 5,0,2,0,-3,-2,2,-2),\\
S_1&=(-2,2,0,0,0,0,2,0;\ -2,2,2,0,2,-2,2,0),\\
S_2&=(0,0,2,0,0,2,0,2;\ -2,0,0,2,-2,2,2,-2).
\end{align*}
Use gauge shift $V=S_0/3$ and Wilson lines $A_1=S_1/3$,
$A_2=S_2/3$, $A_3=0$ on the three $A_2$ planes. Each nonzero
Wilson line is assigned consistently to the two cycles identified
by the order-three rotation. The usual order-three gauge embedding
and modular-invariance conditions are those of
\cite{IMNQ,Giedt,Mirage} (see \cite[Eqs.~(5)--(7f)]{Mirage}).
The $S_i$ belong to $L$, and their Gram matrix is
\[
       (S_i\cdot S_j)=\begin{pmatrix}78&0&0\\0&36&0\\0&0&36\end{pmatrix}.
\]
In particular, the model satisfies even the stronger representative
conditions
\[
 V^2-v^2=8,\quad A_1^2=A_2^2=4,\quad
 V\cdot A_1=V\cdot A_2=A_1\cdot A_2=0.
\]
Every local shift obeys
$(V+nA_1+mA_2)^2-v^2=8+4n^2+4m^2\in2\Z$.
For clarity, relative to the discovery draft we have added the
lattice root $(0^8;1,0,0,0,-1,0,0,0)$ to $V$; the new
embedding is checked directly without relying on equivalence of
all worldsheet phase conventions. The three $S_i$ are independent
modulo $3$ in integer coordinates. These data obey the standard
symmetric $\Z_3$ orbifold consistency conditions, with trivial
discrete torsion. The geometric twist preserves one four-dimensional
supersymmetry at tree level.

\section{Complete massless-spectrum certificate}
Let $Y=(1,\ldots,1)\in\mathbb R^{16}$ and write $Q(p)=Y\cdot p$.
The integer vector $Y$ lies in $L$, and $Y\cdot S_i$ is divisible by $3$ for all $i$, so it also pairs integrally with all shifted matter lattices.
The Abelian subgroup is obtained by taking the Cartan complement
of the surviving roots. The following six vectors, divided by $2$,
are one root from each antipodal surviving pair:
\[
\begin{array}{rrrrrrrr|rrrrrrrr}
0&0&0&0&0&0&0&0&1&-1&-1&1&-1&1&-1&1\\
0&0&0&0&0&0&0&0&1&-1&-1&1&1&-1&1&-1\\
0&0&0&0&0&0&0&0&1&1&1&1&-1&-1&-1&-1\\
0&0&0&2&-2&0&0&0&0&0&0&0&0&0&0&0\\
0&2&0&0&0&0&-2&0&0&0&0&0&0&0&0&0\\
1&-1&1&-1&-1&1&-1&1&0&0&0&0&0&0&0&0
\end{array}
\]
They are mutually orthogonal, each perpendicular to $Y$.
We specify the gauge algebra rather than asserting a particular global
central quotient.

We use the standard symmetric $\Z_3$ spectrum rules
\cite[Sec.~2.4, Eqs.~(2.173)--(2.185)]{Giedt}.
Here the untwisted chiral convention takes $p\cdot V=1/3\pmod 1$.
The other convention conjugates all chiral representations and reverses
the FI sign together, without changing the obstruction.

\paragraph{Untwisted.} Enumerate the $480$ roots of $L$.
In each $E_8$ block these are the permutations of
$(\pm1,\pm1,0^6)$ and the half-integral vectors
$(\pm1/2)^8$ with an even number of minus signs.
Gauge roots have integral products with all three shifts.
For chiral matter select roots satisfying
\[
  p\cdot V=1/3\pmod 1,\qquad p\cdot A_j=0\pmod 1\quad(j=1,2).
\]
Each chosen root occurs in three independent complex-plane copies.
The counts per copy are six states of charge zero and twelve of charge
two. These include the dimensions of non-Abelian representations.

\paragraph{Twisted.} At each of the $27$ fixed points, the shifted
gauge momentum is in the coset
\[
 p\in L+(S_0+n S_1+mS_2)/3,\qquad n,m\in\{0,1,2\}.
\]
Each pair $(n,m)$ is repeated three times since the remaining Wilson
line is zero. The chiral twisted ground-state weights have $p^2=4/3$.
Oscillator-excited weights of potential relevance have $p^2=2/3$ or
$0$. The centralizer and chirality can be checked explicitly.
Write $g=(\theta,t)$ for the constructing element of a fixed point.
If $h=(\theta^k,u)$ commutes with $g$, then
$(1-\theta)u=(1-\theta^k)t$. Since $1-\theta$ is invertible on
all six real internal coordinates, $h=g^k$. Thus the centralizer
has no independent translation or additional projection.
The index of $(1-\theta)$ on each $A_2$ is $3$, giving $27$
fixed points. With the right-moving twist $v_4=(0,1,1,-2)/3$,
the even-minus spinor convention with positive external helicity
gives the three untwisted spinors
$(1,1,-1,-1)/2$, $(1,-1,1,-1)/2$, $(1,-1,-1,1)/2$,
each of twist product $1/3$ modulo $1$. The unique twisted
chiral right-moving spinor at the minimum shifted norm is
$q=(1,-1,-1,1)/2$, with shifted square $q_{\rm sh}^2=1/3$.
For every ground-state weight the corrected $g$-projection phase
in units of $2\pi$ is
\[
 p\cdot V_g-q_{\rm sh}\cdot v_4-\tfrac12(V_g^2-v_4^2)
 =\tfrac12(p^2-q_{\rm sh}^2-P^2+q^2)\in\Z,
\]
where $p=P+V_g$, $P\in L$, $V_g=V+nA_1+mA_2$;
we used $p^2=4/3$, $P^2\in2\Z$, $q^2=1$ and no left
oscillator. This agrees with \cite[Eqs.~(12)--(14), App.~A]{Mirage}.
In our strong representative the vacuum phase is itself trivial.
The conjugate sector supplies CPT partners, not additional independent
chiral multiplets.

For clarity we give a finite certificate for the twisted count.
For an eight-coordinate block $s$ of $S_0+nS_1+mS_2$ enumerate
the integer vectors $z=6p$ in that block. The complete condition for
$z$ is
\[
 z_i\equiv 2s_i+3e\pmod 6\ (i=1,\ldots,8),\quad
 e\in\{0,1\},\qquad \sum_i(z_i-2s_i)\equiv 0\pmod {12}.
\]
Indeed $(z-2s)/3$ is twice a vector of $E_8$, characterized by
common parity of its entries and sum divisible by $4$.
To enumerate all vectors with squared norm at most $48$ it suffices
to take each coordinate in $[-6,6]\cap\Z$ and discard vectors
exceeding the norm bound. The following table records the minimum
squared norm in each block and the multiset of sums of coordinates
among minimizers; an exponent in brackets is a multiplicity.
The result holds for each of $m=0,1,2$.
\[
\begin{array}{c|cc|cc}
 n & \min z_L^2 & \sum z_L & \min z_R^2 & \sum z_R\\ \hline
0&16&8^{[1]}&32&(-8)^{[3]},\ 4^{[6]}\\
1&24&0^{[3]}&24&0^{[3]}\\
2&32&(-8)^{[3]},\ 4^{[6]}&16&8^{[1]}
\end{array}
\]
The minima sum to $48$, so the twisted states are exactly all pairs
of minimizers. In particular there are no oscillator-excited weights of
norm $24$ or $0$ in the $z$ normalization. There are nine ground-state
weights per fixed point; all have charge zero or two because
$Q=(\sum z_L+\sum z_R)/6$.

\begin{center}
\begin{tabular}{lrrr}
\toprule
Sector & Copies & Total $Q=0$ & Total $Q=2$\\
\midrule
Untwisted, three complex planes &3&18&36\\
Twisted, $n=0$ &9&27&54\\
Twisted, $n=1$ &9&81&0\\
Twisted, $n=2$ &9&27&54\\
\midrule
Total gauge-lattice matter weights&&153&144\\
\bottomrule
\end{tabular}
\end{center}
Geometric moduli and the universal dilaton multiplet carry no linear
matter charge. The axionic Green--Schwarz shift of the dilaton is not
a multiplicative charge of a chiral matter polynomial; dilaton
exponentials are not generators of the monoid in \cite{AI}. At generic torus moduli there are
no additional charged winding/momentum states.

\section{The non-Abelian singlet and the anomaly}
For a concrete witness, the two weights
\[
\tfrac12(-1,1,1,-1,1,1,1,1;0^8),\quad
\tfrac12(-1,1,1,1,-1,1,1,1;0^8)
\]
are an untwisted doublet for the fourth root in the displayed list
and singlets for the other five $\mathfrak{su}(2)$ factors.
They have identical Abelian charge and both have $Q=2$.
Two independent copies from different complex planes give the
nonzero epsilon contraction $\epsilon_{ab}X_1^aX_2^b$ with
$Q=4$. As a polynomial in commuting independent fields this
does not vanish. No holomorphic polynomial can have negative
$Q$ since no generator has negative $Q$. This alone disproves
the conjectured sign symmetry of $M$.

We also certify the stronger pure-anomalous-direction witness.
In each untwisted or local twisted sector, partition the $Q=2$
weights into pairs joined by one surviving root. There are six
such doublet species per untwisted plane, three in each of the
six positively charged local sectors, and none in the others:
$24$ distinct species before the common copy factor of three.
The $Q=0$ weights are non-Abelian singlets. Each charged doublet
species has three independent copies. For each species $d$ form
$B_d=\epsilon_{ab}X_{d,1}^aX_{d,2}^b$ using two copies. The Abelian
charge vector of $B_d$ is the sum of the two weights in that
species, since the average of those weights is its Abelian
projection. The exact spectrum sum, with the factor of three,
is
\[
 T=\sum_{p}p=18Y.
\]
Charge-zero weights individually contribute to $T$ in other Abelian
directions but their total is zero: this is also checked directly
by adding the charged pairs. The $24$ species therefore have
paired-weight sum $6Y$. The polynomial $B=\prod_d B_d$ is
nonzero (the polynomial ring is an integral domain), is a
non-Abelian singlet, and has charge $6Y$, with $Q(B)=96$.
The opposite charge is impossible. The next section supplies the smaller witness $Y/2$.

In fact the projection of the entire singlet monoid is exactly
$Q(M)=4\Z_{\geq 0}$. The $Q=0$ fields are singlets and every
charged field is a doublet for exactly one factor. Invariance under
the central element of each $SU(2)$ forces an even number of those
doublets in each invariant term, and the explicit bilinear has
charge $4$. Its powers realize every nonnegative multiple of $4$.
CPT antiparticles do not restore this holomorphic sign symmetry:
conjugate fields are not generators of the conjectured monoid.

For an independent consistency check the integer enumeration verifies,
with multiplicities of all chiral matter weights,
\[
\sum_p p_i p_j p_k =
 \frac{1}{12}(\delta_{ij} T_k+\delta_{ik}T_j+\delta_{jk}T_i).
\]
Thus all orthogonal Abelian directions have zero mixed gravitational
anomaly, and the anomaly tensor has precisely the universal factorized
form \cite[arXiv v1, Eqs.~(25)--(26)]{KN}. Here and throughout, the anomalous
Abelian direction refers to the four-dimensional spectrum; local
fixed-point anomalies need not select the same generator \cite{Gmeiner}. In particular, with $k_Y=2Y^2=32$,
\[
 \Tr Q=288,\qquad \Tr Q^3=1152,\qquad
 \frac{\Tr Q^3}{3k_Y}=\frac{\Tr Q}{24}=12.
\]
Each $SU(2)$ has twelve doublets, so the mixed anomaly coefficient
from $Q=2$ doublets of index $1/2$ is $12$, and the number of doublets
is even. These checks are stronger than just verifying the cubic
anomaly in the anomalous direction.

\section{The entire charge monoid}

Let $L_0$ be the integer span of the $Q=0$ matter-weight
vectors (in physical Euclidean units); its generators are already
non-Abelian singlets. The following strengthens the positive-cone failure.

\begin{theorem}
For the model above, $L_0$ has rank nine, and if $b$ is the
charge vector of any charged doublet bilinear then
\[
 M=L_0+\Z_{\geq0}b\cong\Z^9\oplus\Z_{\geq0},
 \qquad Q(b)=4,\qquad M\cap\mathbb RY=\Z_{\geq0}(Y/2).
\]
Writing $\pi$ for orthogonal projection within the Abelian Cartan
onto $Y^\perp$, the image $\pi(M)$ is a rank-nine lattice containing
$L_0$ with index two. The real cone of $M$ is precisely the half-space
$Q\geq0$ in the Abelian Cartan.
\end{theorem}

\begin{proof}
The spectrum without the common factor of three consists of 51
distinct neutral singlet weights and 24 charged doublet species, four
for each factor. The 51 weights sum to zero, so the monoid they
generate equals their integer span: the negative of each weight is
the sum of all the others. They are orthogonal to the six gauge
roots and to $Y$; an exact integer row reduction gives rank nine.

For each factor, any two of its four species (including two distinct
copies of a single species) can be contracted with epsilon. This
gives ten bilinear charge vectors for each factor, hence 60 total.
Every invariant monomial has even degree in the doublets for each
factor, by the center of that $SU(2)$. Its Abelian charge can
therefore be written as a sum of these bilinear charges and neutral
weights: pair up its fields for each factor, replacing the pairs
by nonzero epsilon contractions using the independent copies as
necessary. Conversely all those generators occur and their products
are nonzero. This argument concerns charge vectors, not an assertion
that every original invariant polynomial equals such a product.

In the integer units $z=6p$, the ancillary script
\texttt{check\_w24\_monoid.py} performs Euclidean row reduction of
the neutral generators, using only unimodular row operations.
Membership of each of the 59 differences of bilinear charge vectors
from a fixed one is tested by successive exact integer division
in the row-echelon basis. Both independently enumerated spectra
give the same 51 neutral weights and 60 bilinear charges, and every
difference belongs to $6L_0$. Thus $M=L_0+\Z_{\geq0}b$; the
sum is direct because $Q(b)=4$ and $Q(L_0)=0$.

For an explicit smaller pure-anomalous witness, the following four
rows in $6p$ units are respectively two bilinear charge vectors
and two neutral singlet weights:
\[
\begin{array}{rrrrrrrr|rrrrrrrr}
1&1&-1&1&1&3&1&1&1&3&1&3&3&-1&1&5\\
2&2&-2&2&2&6&2&2&5&3&-1&-3&3&1&-1&1\\
0&0&0&0&0&0&0&0&-3&-3&3&3&-3&3&3&-3\\
0&0&6&0&0&-6&0&0&0&0&0&0&0&0&0&0
\end{array}
\]
They sum to $3Y$ in integer units, that is $Y/2$ in physical
units. Each row is verified to be in the stated set of generators.
A pure anomalous vector of $Q=4$ would be $Y/4$, which in $6p$ units
has half-integral coordinates, whereas all the generators have
integer coordinates. More generally a pure anomalous charge $4n$
requires $n$ even; powers of the displayed product realize all
$8\Z_{\geq0}$. Finally, $2b-Y/2\in L_0$ since $Y/2\in M$ and
$Q(Y/2)=8$. Thus $2\pi(b)\in L_0$, while $\pi(b)\notin L_0$
by the same half-integrality in $6p$ units. Projection gives
$L_0+\Z\pi(b)$ and the asserted index. Since $L_0$ spans the
nine-dimensional kernel and $Y/2\in M$, the cone is the asserted
half-space.
\end{proof}

\section{Anomaly-free projection: a class theorem and a limitation}

Let $H$ be a connected semisimple group and let the finite chiral
matter representation be a direct sum of species $R_i$ with
$m_i$ independent copies and a common Abelian charge $q_i$ per
species. Let $\pi$ restrict charges to any rational Abelian
subspace on which the mixed gravitational charge trace vanishes.
In particular, for the standard universal Green--Schwarz setting
this can be the anomaly-free subspace.

\begin{theorem}
Suppose that for every species there is some nonconstant
$H$-invariant homogeneous polynomial using only its $m_i$ copies.
Then the projection of the holomorphic $H$-singlet charge monoid
onto the trace-zero subspace is a lattice.
\end{theorem}
\begin{proof}
If the polynomial for species $i$ has degree $e_i>0$, then
$e_i\pi(q_i)$ belongs to the projected monoid $P$.
The trace condition is $\sum_i m_i\dim(R_i)\pi(q_i)=0$.
Multiply this relation by a common multiple of the $e_i$.
It gives a zero relation with strictly positive integral
coefficients among the vectors $e_i\pi(q_i)$. Hence the negative of
each of these vectors belongs to $P$. For any $u\in P$, write
$u=\sum_i a_i\pi(q_i)$ with $a_i\geq0$ integers (take an
Abelian-weight component and a monomial therein). For a common
multiple $e$ of the $e_i$, $-eu\in P$, so
$-u=(e-1)u-eu\in P$. The projected charge set is additive
and discrete in the rational charge lattice, hence is a lattice.
\end{proof}
This includes purely Abelian matter; all real-type representations
via a quadratic invariant; self-dual representations with at least
two copies via their invariant pairing; and arbitrary irreducibles
with at least $\dim R_i$ copies via their determinant (semisimplicity
makes the determinant character trivial). In particular, for
factorizable symmetric $\Z_3$ gauge-shift orbifolds with at most
two independent Wilson lines and non-Abelian gauge algebra a
product of $A_1$ factors, the independent copies and self-duality
satisfy the criterion. This uses the usual untwisted multiplicity
three and fixed-point multiplicity at least three; no extra
discrete projections are assumed. The conclusion need not have
full rank if some anomaly-free directions have no charged matter.
For an arbitrary spectrum the projected monoid of all matter
charges, without the $H$-singlet condition, is automatically a group
by the trace relation. It is imposing non-Abelian invariance
that is difficult.

Anomaly cancellation alone does not prove the proposed general
anomaly-free positive-cone statement. As a field-theoretic example
take $SU(5)\times U(1)$ chiral matter
$\mathbf{10}_1\oplus\overline{\mathbf5}_{-3}\oplus\mathbf1_5$.
The $SU(5)^3$ anomaly cancels; the $SU(5)^2U(1)$ anomaly is
$3/2-3/2=0$, while the mixed gravitational and cubic Abelian
anomalies are $10-15+5=0$ and $10-135+125=0$.
The classical invariant ring on
$\mathbf{10}\oplus\overline{\mathbf5}$ is constant
(the well-known one-family $SU(5)$ example \cite{ADS,SS}).
Indeed the open set of rank-four bivectors is a single
$SL_5$ orbit. In a decomposition into its four-dimensional
symplectic support and a complementary line, the stabilizer contains
$Sp_4$ and arbitrary shears from that line into the support.
It acts transitively on covectors nonzero on the support:
$Sp_4$ adjusts the restricted nonzero covector and the shears
adjust its value on the line. Hence the pair has a dense orbit and
every polynomial invariant is constant. The singlet thus generates
the monoid $5\Z_{\geq0}$ even though its $U(1)$ is anomaly-free.
We do not have a heterotic realization of this entire spectrum;
related hidden-sector one-family constructions have other matter
at the orbifold point \cite{HKK}. The unrestricted heterotic
anomaly-free projection conjecture remains open.

\section{Weak-gravity and dilaton implications}

The one-sided holomorphic monoid is not a one-sided physical
charge spectrum: CPT gives antiparticles, which are not additional
holomorphic chiral variables. Therefore sign reversal of physical
multiparticle charges need not supply an FI-canceling scalar.
Moreover the anomalous vector couples to the shifting axion and
is massive by the Green--Schwarz/St\"uckelberg mechanism.

There is an explicit standard perturbative massive tower in this
example. Put $E=\{p:p\cdot r=0\text{ for every surviving root }r\}$
and $E_0=E\cap Y^\perp$. The rank-nine lattice
$\Gamma=3(L\cap E_0)$ has integral products with $V,A_1,A_2$,
so each $p\in\Gamma$ is an allowed untwisted pure gauge momentum
with zero physical torus momentum and winding (choose the integral
torus momenta canceling the Wilson-line shifts). For $p\ne0$,
choose left oscillator number zero and a right NS spacetime
fermion at level $1/2$ with $p^2/2-1$ noncompact right-moving
bosonic oscillators at integral levels (e.g. level one).
These light-cone states have trivial internal twist and satisfy
GSO and level matching, with tree-level string-frame mass
\[
 \frac{\alpha'M^2}{4}=\frac{p^2}{2}-1.
\]
This is a concrete infinite lattice of perturbative charge
eigenstates in the anomaly-free Cartan. The corresponding
tree-level sublattice WGC for commuting-shift heterotic orbifolds
is already established in \cite[arXiv v3, Sec.~3.2]{HRR}; we do not claim
priority for that general theorem or control radiative corrections,
the fully shifted background, or the complete minimal mass at
every charge. In particular no ordinary WGC violation follows.

Along the matter origin, in the leading four-dimensional
Einstein-frame action \cite[Sec.~2.2]{BD}, $s=\operatorname{Re}S$,
$K=-\log(S+\bar S)$, $f_Y=k_Y S$ and $D_Y\propto s^{-1}$.
Thus $V_D=C s^{-3}$ with $C>0$, and the canonically normalized
dilaton $\varphi=(M_{\mathrm{Pl}}/\sqrt2)\log s$ gives
$M_{\mathrm{Pl}}|\partial_\varphi V_D|/V_D=3\sqrt2$.
At this order there is no finite-dilaton stationary point on that
trajectory. This does not stabilize the other moduli or
establish an all-orders potential/no-go theorem; the weak-coupling
limit and the absence of an FI-canceling massless-scalar direction
are consistent with, not proofs of, the distance and de Sitter conjectures.

\section{Scope and reproducibility}
The sign of the leading FI parameter is positive in this convention,
being proportional to $\Tr Q$ \cite[Eq.~(1.2)]{AI}; see also \cite{DSW,KN}. The leading
massless-scalar D-term $\xi_Y+\sum_p Q(p)|\phi_p|^2$ cannot vanish at
finite positive $\xi_Y$. This is the very obstruction that the original
positive-cone conjecture was intended to rule out. It is not a claim
that a stable supersymmetric finite-coupling solution with uncanceled
FI term exists. Dilaton dynamics, other branches involving massive
degrees of freedom, nonperturbative physics, and full loop-corrected
spacetime tadpole cancellation are outside this result. A statement
restricted by definition to already loop-corrected supersymmetric
vacua would therefore require separate analysis. The weak-gravity and runaway observations above are restricted to the stated perturbative or leading-potential regimes.

The accompanying \texttt{check\_w24.py} implements the above bounded
integer enumeration, checks every sector and the pairing into
representations, sums all Cartan anomaly components, and constructs
the charge of the polynomial. It requires only the Python standard
library. In particular, it independently reproduces the cited
authors' original non-Wilson-line example \cite[Eqs.~(2.5)--(2.6)]{AI}
with the same chiral convention. The second certificate, \texttt{audit\_w24\_independent.py},
uses a different algorithm: Weyl reflection closure from a simple-root
basis for the $480$ roots, and dynamic programming for the exact
minimum of each shifted block (without an imposed norm cutoff).
For each coordinate, fix its residue modulo $12$ and choose
all nearest representatives; minimizing by prefix sum modulo $12$
then finds all global minimizers. It also verifies the strong
embedding, right-moving chirality, local projection phases, the
published benchmark and the full cubic tensor. The third, \texttt{check\_w24\_monoid.py}, reconstructs both enumerations and independently verifies the integral-lattice claim by unimodular reductions and the six-field witness. All three certificates are
available as ancillary files and in the \href{https://github.com/long-mathematics/swampland-conjectures}{project repository}.

\paragraph{Priority.}
The earlier nearby question of Cleaver, Faraggi, Manno and
Timirgaziu \cite{Cleaver} concerns the absence of simultaneously
D-flat and stringently F-flat directions in a different free-fermionic
model; it does not exclude all D-flat directions.
The models classified by Giedt \cite{Giedt} are restricted to
standard-like gauge spectra, whereas our model has no $SU(3)$ factor.
Type I examples noted in \cite[Sec.~4]{AI} are outside the heterotic
hypothesis. A targeted title, citation-string and full-text search found
no published resolution by this obstruction, but does not establish
exhaustive priority or inequivalence to previously cataloged embeddings.
Independent specialist review remains desirable.

\end{document}